\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\theoremstyle{definition}

\newcommand{\Perm}{\mathcal{P}}
\newcommand{\ones}{\mathbf{1}}

\title[Symmetric rendezvous on four locations]{Tighter bounds for symmetric rendezvous on four locations}
\author{Vamshi Jandhyala}
\date{17 December 2026}

\begin{document}

\begin{abstract}
Two players each visit one of four locations per day, following the same randomised rule, with
no common labelling of the locations, and the game ends when they choose the same location. Let $M_4$ be the least expected meeting day, counting the first day as day one. Du recently
proved $3.520020 \le M_4 < 3.562128$. We prove
\[
3.5211299 \le M_4 < 3.5569284 .
\]
The upper bound comes from a two-stage renewal strategy whose second stage exploits what a failed
round reveals. The lower bound refines Du's certificate on the histories that do not open with a
wait or a tour, and replaces a single semidefinite certificate by a case analysis on the mass of
those histories. We also prove limits on the method: with Du's history tree, prefix plan and
continuation bounds, no certificate of this kind exceeds $3.5224437$, and with Du's tree and any
valid continuation bounds, none exceeds $3.5543206$. Numerical experiments indicate that the
continuation bounds for the posterior states, more than the depth of the tree, now limit the
lower bound. Every bound is checked in exact integer or rational arithmetic.
\end{abstract}
\maketitle

\section{Introduction}

Two friends agree to meet for coffee in a town with four caf\'es, but forget to say which one.
Each morning each of them walks to one caf\'e and waits there for the day. They cannot
communicate, they have no common names for the caf\'es, and they have agreed only to use the
same rule. How quickly can they expect to meet?

This is the symmetric rendezvous problem on four locations, often called the Mozart caf\'e
problem. Alpern posed the rendezvous search problem and its symmetric version
\cite{Alpern1995,AlpernGal2003}. Anderson and Weber \cite{AndersonWeber1990} introduced the
strategy that bears their name: in blocks of $n-1$ days, a player either waits at its starting
location or tours the other $n-1$ locations in a random order, choosing independently in each
block. Weber proved that this strategy is optimal on three locations \cite{Weber2012}, and in a
preprint described a better strategy on four \cite{Weber2009}. Cembrano, Fischer and Klimm showed that it is not
optimal on any finite number $n\ge 4$ of locations \cite{CFK2026a}, and its asymptotic optimality
has since been disproved twice \cite{CFK2026b,Du2026}; Long proved that $M_n/n$ converges
\cite{LongHexagon}. Alpern collects open problems in rendezvous search in \cite{Alpern2013}.

The exact value on four locations is open. Let $M_4$ be the infimum, over all admissible
symmetric strategies, of the expected first meeting day, with the first visit counted as day one.
Du \cite[Theorem~1.2]{Du2026} proved
\begin{equation}\label{eq:du}
3.520020047429838 \le M_4 < 3.562127632558436 .
\end{equation}
The lower bound is computer-assisted: Du turns a finite tree of private histories into a quadratic
form, and certifies by a positive semidefinite plus nonnegative decomposition that the form is
large on the simplex. Long's public repository of AI-assisted research drafts \cite{Long2026}
has since lowered the upper end to $3.560950675784$, with a law on $1{,}186$ words of length $18$,
and refines Du's finite-horizon estimate \cite[Theorem~13.1]{Du2026} to a geometric one.

A single observation drives our upper bound. Suppose that in a round of three days each player
either waits at home or tours the other three locations. If one waits and the other tours, they
meet within the round. So a failed round tells each player that the other made the same choice,
and the two players can switch rules together without communicating. Even six short words in a
second stage beat Du's upper bound (Section~\ref{sec:upper}).

\begin{theorem}\label{thm:main}
\[
\frac{42253559}{12000000} \;\le\; M_4 \;<\;
\frac{8642218548713593653140190754107302755}{2429685841137956067665655775020875756}.
\]
In decimals, $3.5211299 \le M_4 < 3.5569284$.
\end{theorem}

The interval has width $0.0358$, against $0.0421$ in \eqref{eq:du}. The lower bound is the
first improvement on Du's; the upper bound improves both Du's and Long's. The upper bound is proved in
Section~\ref{sec:upper} and the lower bound in Section~\ref{sec:lower}. A lower bound that moves
by $0.0011$ invites the question of how far the method can go. Section~\ref{sec:limits} answers it
for Du's tree.

\begin{theorem}\label{thm:limits}
Consider certificates of Du's form \cite[Proposition~9.1 and Lemma~9.2]{Du2026}, that is, lower
bounds on $\min_x x^{\mathsf T} C_\beta x$ over the simplex, on Du's $6{,}298$-leaf tree of private
histories with his rule for unequal histories.
\begin{enumerate}
\item With Du's prefix plan and continuation charges, and any choice of the formal charge, no such
certificate proves more than $M_4 \ge 3.5224437$.
\item With any prefix plan and any valid continuation charges, no such certificate proves more
than $M_4 \ge 3.5543206$.
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}
  \draw[-{Latex}] (0,0) -- (13.3,0);
  \draw (0.968,-0.08) -- (0.968,0.08); \node[below,font=\scriptsize] at (0.968,-0.1) {3.52};
  \draw (3.734,-0.08) -- (3.734,0.08); \node[below,font=\scriptsize] at (3.734,-0.1) {3.53};
  \draw (6.5,-0.08) -- (6.5,0.08); \node[below,font=\scriptsize] at (6.5,-0.1) {3.54};
  \draw (9.266,-0.08) -- (9.266,0.08); \node[below,font=\scriptsize] at (9.266,-0.1) {3.55};
  \draw (12.032,-0.08) -- (12.032,0.08); \node[below,font=\scriptsize] at (12.032,-0.1) {3.56};
  \fill[blue!12] (1.281,0.02) rectangle (11.182,0.35);
  \draw[thick] (0.974,0) -- (0.974,0.55) node[anchor=south east,font=\scriptsize,align=right,inner xsep=1pt] {Du\\lower};
  \draw[thick,blue!70!black] (1.281,0) -- (1.281,1.35) node[anchor=south east,font=\scriptsize,align=right,inner xsep=1pt] {this\\paper};
  \draw[densely dashed] (1.644,0) -- (1.644,2.05) node[above,font=\scriptsize,align=center] {ceiling, Du's data};
  \draw[densely dashed] (10.461,0) -- (10.461,1.35) node[above,font=\scriptsize,align=center] {ceiling,\\Du's tree};
  \draw[thick,blue!70!black] (11.182,0) -- (11.182,0.55) node[above,font=\scriptsize,align=center] {this\\paper};
  \draw[thick] (12.621,0) -- (12.621,1.35) node[above,font=\scriptsize,align=center] {Du\\upper};
  \node[font=\scriptsize] at (6.2315000000000005,0.6) {$M_4$ lies here};
\end{tikzpicture}
\caption{The bounds on $M_4$. Solid lines are proved bounds (black: Du \cite{Du2026}; blue:
Theorem~\ref{thm:main}). Dashed lines are the ceilings of Theorem~\ref{thm:limits}: no certificate
built on Du's tree can cross them, with his data (left) or with any valid data (right).}
\label{fig:numberline}
\end{figure}

Figure~\ref{fig:numberline} places these numbers on one line. Part~(1) says that our lower bound
is within $0.0014$ of everything Du's certificate data can give. Part~(2) leaves room on Du's tree,
but only if the continuation charges improve. Section~\ref{sec:limits} reports numerical
experiments that locate the obstruction: raising the charges for the posterior states moves the
attainable bound five to seven times as much as refining the tree.

\subsection*{Data}
All certificates are rational. The verification scripts, the strategy law, the tangent vectors and
the witness laws are listed in Section~\ref{sec:data}. The lower bound also reads two data files
from Du's public archive \cite{DuArchive}.

\section{The model}\label{sec:model}

We use Du's formulation \cite[Section~8]{Du2026}, which we summarise. Condition on distinct
first-day locations. Each player calls its first location $0$ and privately orders the other
three locations uniformly at random. Write $R_4$ for the infimum of the expected number of
additional days until the meeting. Since the first locations coincide with probability $1/4$,
\begin{equation}\label{eq:M}
M_4 = 1 + \tfrac34 R_4 .
\end{equation}
A \emph{canonical history} records visits by labels, introducing unused labels in increasing
order: after $k$ labels have appeared, the next label lies in $\{0,\dots,\min(3,k)\}$. Presampling
each player's private randomness along the hypothetical execution in which no meeting occurs
turns a strategy into a probability law on infinite canonical histories. The two players'
histories are independent copies, and every law arises from an admissible strategy. No bound on
memory is imposed.

The relative permutation $\pi$ maps the second player's labels to the first player's. Given
distinct homes it is uniform on $\Perm=\{\pi\in S_4:\pi(0)\ne0\}$, of size $18$. A visit pair
$(a,b)$ removes the permutations in $E_{ab}=\{\pi:\pi(b)=a\}$. If two histories agree and have
introduced $j$ labels, the survivors are uniform on
$U_j=\{\pi: \pi(i)\ne i \text{ for } i<j\}$, with $(|U_1|,\dots,|U_4|)=(18,14,11,9)$. Let
$\rho_j$ be the infimum of the expected additional time from this posterior; then $\rho_1=R_4$.

\section{The upper bound}\label{sec:upper}

\subsection{A two-stage renewal strategy}
In a three-day round a player either \emph{waits} (visits $0,0,0$) or \emph{tours} (visits
$1,2,3$). If one waits and the other tours, the opponent's home is uniform among the tourer's three
other labels, so they meet within the round after two days on average. Hence a failed round of
two waiters, or of two tourers, is common knowledge. The strategy has two stages, shown in
Figure~\ref{fig:strategy}.

\begin{enumerate}
\item \emph{First stage.} Wait with probability $p$, otherwise tour. After a failed wait, repeat
the first stage. After a failed tour, go to the second stage, keeping the labels.
\item \emph{Second stage.} Wait for three days with probability $q$; otherwise draw a word of
length $h$ from a law $w$ and follow it. Every word starts with a tour. After a failed wait,
repeat the second stage with fresh choices. After a failed word, return to the first stage,
keeping home as $0$ and reshuffling labels $1,2,3$ independently and uniformly.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[box/.style={draw,rounded corners,align=center,
  minimum width=34mm,minimum height=10mm,font=\small}, lab/.style={font=\scriptsize,align=center}]
  \node[box] (s1) at (0,0) {first stage\\wait $p$, tour $1-p$};
  \node[box] (s2) at (7.2,0) {second stage\\wait $q$, word $1-q$};
  \node[box] (meet) at (3.6,-2.9) {meet};
  \draw[-{Latex}] (s1.15) -- node[lab,above] {both tour and miss:\\$\pi$ a derangement} (s2.165);
  \draw[-{Latex}] (s2.195) -- node[lab,below] {both use words and miss:\\reshuffle labels $1,2,3$} (s1.345);
  \draw[-{Latex}] (s1.north west) ++(0.5,0) arc[start angle=0,end angle=270,radius=0.32] node[lab,left=6pt,pos=0.3] {both wait};
  \draw[-{Latex}] (s2.north east) ++(-0.5,0) arc[start angle=180,end angle=-90,radius=0.32] node[lab,right=6pt,pos=0.3] {both wait};
  \draw[-{Latex}] (s1.south) |- node[lab,left,pos=0.3] {one waits,\\one tours} (meet.west);
  \draw[-{Latex}] (s2.south) |- node[lab,right,pos=0.3] {otherwise} (meet.east);
\end{tikzpicture}
\caption{The renewal strategy of Section~\ref{sec:upper}. A failed round is common knowledge,
so both players change stage together.}
\label{fig:strategy}
\end{figure}

The unequal lengths cause no ambiguity: a waiter who survives three days knows the other waited,
and a word user who survives the first three days knows the other is also using a word. A pair of
first-stage tours survives exactly when $\pi$ has no fixed point, because the first day has
excluded $\pi(0)=0$ and the tour tests labels $1,2,3$ in order. So the second stage begins with
$\pi$ uniform on the nine derangements, and repeated mutual waits leave this posterior unchanged.
Reshuffling labels $1,2,3$ independently restores the uniform law on $\Perm$, since
$\pi(0)\ne 0$ is still known. This justifies the return to the first stage.

For a law with positive integer weights $w_u$, summing to $Q$, on words of length $h$, put
\[
S_t=\sum_{u,v} w_u w_v\,\#\{\pi \text{ a derangement}: u_i\ne \pi(v_i) \text{ for } 1\le i\le t\},
\qquad S_0=9Q^2 .
\]
In words, $S_t$ counts weighted pairs of words and derangements that survive the first $t$ days.
Given two word users, the expected days spent before meeting or exhausting the words, and the
probability of exhausting them, are
\[
A=\frac{1}{S_0}\sum_{t=0}^{h-1} S_t, \qquad B=\frac{S_h}{S_0}.
\]
A first-stage pair of tours spends $(18+14+11)/18=43/18$ days on average and fails with
probability $9/18$. Writing $R$ and $D$ for the expected remaining days in the two stages,
\begin{align*}
R&=p^2(3+R)+4p(1-p)+(1-p)^2\bigl(\tfrac{43}{18}+\tfrac12 D\bigr),\\
D&=q^2(3+D)+4q(1-q)+(1-q)^2(A+BR).
\end{align*}
Read each line by the three kinds of pair: two waiters spend three days and repeat the stage, a
waiter and a mover meet after two days on average, and two movers pay their elapsed days and pass
to the next stage with the probability that they miss.
With $a(x)=(4x-x^2)/(1-x^2)$ and $k(x)=(1-x)/(1+x)$ this solves to
\begin{equation}\label{eq:R}
R=\frac{a(p)+k(p)\bigl[\tfrac{43}{18}+\tfrac12\bigl(a(q)+k(q)A\bigr)\bigr]}{1-\tfrac12 k(p)k(q)B}.
\end{equation}
The denominator is at least $1/2$. For $p,q<1$ mutual waits end almost surely, and a full cycle
returns to its start with probability at most $1/2$, so $R$ is the strategy's expected value.

\subsection{Six words}
Take $p=q=8/25$ and the six words of length five, drawn uniformly, in Table~\ref{tab:six}.
Each tour of $\{1,2,3\}$ appears once, followed by two further visits that depend on the tour.

\begin{table}[h]
\centering
\begin{tabular}{cccccc}
\toprule
$123\,|\,33$ & $132\,|\,01$ & $213\,|\,33$ & $231\,|\,20$ & $312\,|\,10$ & $321\,|\,02$\\
\bottomrule
\end{tabular}
\caption{Six second-stage words. The bar marks the end of the tour.}
\label{tab:six}
\end{table}

Direct enumeration gives $(S_0,\dots,S_5)=(324,252,198,162,114,74)$, so $A=1050/324$ and
$B=74/324$. Then \eqref{eq:R} gives $R=19857219/5816431$ and
\[
M_4 \le 1+\tfrac34 R=\frac{82837381}{23265724}<3.560491,
\]
already below Du's upper bound. Within a restricted class this table is optimal: among the $16^6$
ways to append a deterministic pair of visits to each uniformly chosen tour, the least possible
$S_4$ is $114$ and the least possible $S_5$ is $74$, and Table~\ref{tab:six} attains both. The
verification is a branch-and-bound enumeration over the $16^6$ assignments.

\subsection{Longer words}
Take $p=31961/100000$, $q=31266/100000$ and the law on $1{,}850$ words of length $18$ in the file
\texttt{strategy.csv}, with integer weights summing to $10^8$. Each word begins with a tour.
Exact counting gives
\[
S_0=9\cdot10^{16},\qquad \sum_{t=0}^{17}S_t=358173669184241742,\qquad S_{18}=151230524633214,
\]
and \eqref{eq:R} gives $R=3.4092378542\ldots$ and the upper bound of Theorem~\ref{thm:main}.
The law was found by a heuristic local search that moves probability between words and proposes
new low-cost words; the proof uses only the law and the counts.

\section{The lower bound}\label{sec:lower}

\subsection{Du's certificates}\label{sec:du}
We recall the parts of \cite[Sections~9--11]{Du2026} that we use. Fix a complete finite tree of
canonical histories with leaf set $L$. For leaves $u\ne v$, the cost $F(u,v)$ counts the expected
days, normalised by $|\Perm|$, when both players follow their words and then a coordinator who
sees both histories, but not $\pi$, chooses the remaining visits; while one word still has
prescribed visits, the coordinator chooses only the other player's visit
\cite[(40)--(42)]{Du2026}. For a nonempty prefix $p$, the cost $f_p$ is the elapsed survival plus
$|U_{k}|q_{k}/18$, where $k$ is the number of labels in $p$ and $q_k$ is a \emph{continuation
charge}, a proposed lower bound for $\rho_k$; and $F(u,u)=f_u$. A \emph{prefix plan} is a
nonnegative vector $\beta$ on the nonempty proper prefixes with $\sum_{p\prec u}\beta_p\le1$ for
each leaf $u$. Du's matrix is
\begin{equation}\label{eq:C}
C_\beta(u,v)=\Bigl(1-\sum_{p\prec u,\ p\prec v}\beta_p\Bigr)F(u,v)+\sum_{p\prec u,\ p\prec v}\beta_p f_p .
\end{equation}
In words, a pair of leaves pays the stopping cost $f_p$ at each prefix they share, weighted by
$\beta_p$, and the terminal cost $F(u,v)$ with whatever weight is left.

\begin{proposition}[{\cite[Proposition~9.1]{Du2026}}]\label{prop:stop}
If the charges are valid ($0\le q_k\le\rho_k$), every admissible continuation with mean $V$ and
leaf law $x$ satisfies $V\ge x^{\mathsf T}C_\beta x$.
\end{proposition}

Du's Theorem~10.1 supplies the charges $q_2=13/4$, $q_3=161/50$, $q_4=3251/1000$ for the global
tree \cite[(51)]{Du2026}. The state-one charge is the unknown $R_4$ itself, and Du's Lemma~9.2
closes this circularity. We need a version in which the prefix plan may depend on the law. Write
$C_\beta(r)$ for \eqref{eq:C} with $q_1=r$.

\begin{lemma}\label{lem:closure}
Let $s>0$ and $\ell\ge s$, and let $\mathcal B$ be a set of prefix plans, possibly on different
complete trees. Suppose that for every strategy there is $\beta\in\mathcal B$ with
$x_\beta^{\mathsf T}C_\beta(s)x_\beta\ge\ell$, where $x_\beta$ is the strategy's leaf law on the
tree of $\beta$. Then $R_4\ge\ell$.
\end{lemma}

\begin{proof}
This is Du's proof of \cite[Lemma~9.2]{Du2026}, with the plan chosen per strategy. Each
$C_\beta(r)$ is affine and entrywise nondecreasing in $r$, and $C_\beta(0)\ge J$ entrywise, where
$J$ is the all-ones matrix, because every leaf and every prefix costs at least the first day.
Suppose $R_4<s$. For a strategy with finite mean $V$ and its plan $\beta$,
Proposition~\ref{prop:stop} at the valid charge $q_1=R_4$ gives
\[
V\ \ge\ \Bigl(1-\tfrac{R_4}{s}\Bigr)x^{\mathsf T}C_\beta(0)x+\tfrac{R_4}{s}\,x^{\mathsf T}C_\beta(s)x
\ \ge\ 1-\tfrac{R_4}{s}+\tfrac{R_4}{s}\ell\ \ge\ R_4+\Bigl(1-\tfrac{R_4}{s}\Bigr).
\]
The gap $1-R_4/s>0$ does not depend on the strategy, which contradicts the definition of $R_4$.
So $R_4\ge s$, and monotonicity gives $V\ge x^{\mathsf T}C_\beta(R_4)x\ge
x^{\mathsf T}C_\beta(s)x\ge\ell$ for every strategy.
\end{proof}

Du's global tree has $6{,}298$ leaves of depths six to twelve and a plan $\beta$ supported on
prefixes of length at least three \cite[Section~10.2]{Du2026}. Take
\[
s=\frac{30240239}{9000000}=3.3600265\ldots,
\]
Du's formal charge. From Du's integer factor $Z$ we form a positive semidefinite $G$ by adding to
$ZZ^{\mathsf T}/(2\cdot10^7)^2$ the edge matrices $d_{uv}(e_u-e_v)(e_u-e_v)^{\mathsf T}$, with
$d_{uv}\ge0$ chosen to clear negative off-diagonal entries, exactly as in
\cite[(53)--(55)]{Du2026}. The check gives
\begin{equation}\label{eq:decomp}
C_\beta(s)-sJ=G+N,\qquad G\succeq0,\qquad N\ge0 \text{ entrywise}.
\end{equation}
This proves $x^{\mathsf T}C_\beta(s)x\ge s$, which is Du's bound up to his extra
$\epsilon\approx1.7\cdot10^{-7}$. The question is how to gain more from the same data.

\subsection{Where the slack is}
Call a leaf \emph{regular} if it begins with $000$ or $123$, and \emph{exceptional} otherwise.
There are $860$ exceptional leaves. Let $r$ be the mass of the exceptional leaves under the
leaf law. A law concentrated on the regular leaves mixes waiting and touring, and for such laws a
direct computation puts the form about $0.018$ above $s$. A law with substantial exceptional mass is where
\eqref{eq:decomp} is tight. We treat the two regimes separately (Figure~\ref{fig:split}).

\begin{figure}[t]
\centering
\begin{tikzpicture}
  \fill[orange!30] (0,0.15) rectangle (2.4,0.75);
  \fill[blue!18] (2.4,0.15) rectangle (6.4,0.75);
  \fill[blue!35] (6.4,0.15) rectangle (12,0.75);
  \draw[-{Latex}] (0,0) -- (12.5,0) node[right,font=\small] {$r$};
  \foreach \x/\t in {0/0,2.4/0.018,6.4/0.215,12/1}
    { \draw (\x,-0.1) -- (\x,0.1); \node[below,font=\scriptsize] at (\x,-0.12) {\t}; }
  \node[font=\scriptsize,align=center] at (1.2,0.45) {stop at $000$, $123$};
  \node[font=\scriptsize] at (4.4,0.45) {planes, $t=0.003$};
  \node[font=\scriptsize] at (9.2,0.45) {planes, $t=0$};
  \node[font=\scriptsize] at (1.2,-0.7) {gain $\ge 0.00160$};
  \node[font=\scriptsize] at (4.4,-0.7) {gain $\ge 0.00155$};
  \node[font=\scriptsize] at (9.2,-0.7) {gain $\ge 0.00148$};
\end{tikzpicture}
\caption{The case split on the exceptional mass $r$. A small $r$ is handled with a different
prefix plan, which stops at the two regular openings. Otherwise each exceptional history gets
its own supporting plane for the quadratic form $x^{\mathsf T}Gx$. The gain is the excess over
Du's formal charge $s$ in conditional days. The axis is not to scale.}
\label{fig:split}
\end{figure}

\subsection{Small exceptional mass}
Suppose $r\le 0.018$. Write $p$ and $v=1-r-p$ for the masses of leaves beginning $000$ and $123$.
Change the plan: put full weight $1$ on the prefixes $000$ and $123$ and zero below them, and keep
$\beta$ elsewhere. Du's plan vanishes on prefixes of length one and two, so this is a prefix plan,
and it changes no entry involving an exceptional leaf. Two players who both open with $000$ then
cost $A=3+s$, two who both open with $123$ cost $B=43/18+q_4/2$, and mixed regular openings cost
exactly $2$. With $a_i$ and $b_i$ the least entries of row $i$ against the two regular blocks,
and the bound $2$ on every entry of $C$,
\[
x^{\mathsf T}C(s)x\ \ge\ Ap^2+4pv+Bv^2+2r^2+2r\min_{i}\,(a_ip+b_iv).
\]
The terms are, in order, two waiters, a waiter and a tourer (counted in both orders, at cost $2$),
two tourers, two exceptional histories, and an exceptional history against a regular one.
For each exceptional $i$ we minimise over real $p$ by completing the square, which leaves a
concave quadratic in $r$; its minimum on $[0,0.018]$ is at an endpoint. Checking both endpoints
for every pair $(a_i,b_i)$ gives
\[
x^{\mathsf T}C(s)x\ \ge\ \frac{867850605965396981}{258163825500000000} \;>\; s+0.00160 .
\]

\subsection{Refining the exceptional histories}
For $r\ge 0.018$ we first refine the tree. Replace each exceptional leaf $u$ by its children
$u0,u1,u2,u3$. (Non-canonical children receive zero mass from every strategy; including them only
enlarges the simplex.) Following Du's refinement theorem \cite[Theorem~11.1]{Du2026}, give the
former leaf $u$ the unused budget $1-\sum_{p\prec u}\beta_p$ as a new prefix coefficient, so that
two children of the same $u$ cost exactly $C_\beta(u,u)$. Let $P$ be the matrix sending each new
leaf to its old ancestor. For new leaves with different old ancestors, the extra prescribed visit
restricts the coordinator, so the terminal cost can only rise. Du discards this increase. We keep
it:
\begin{equation}\label{eq:refine}
\begin{gathered}
C'(s)-sJ=P^{\mathsf T}GP+\widetilde N,\qquad \widetilde N=P^{\mathsf T}NP+\Delta,\\
\Delta_{u'v'}=\Bigl(1-\sum_{p\prec u,\,p\prec v}\beta_p\Bigr)\bigl(F(u',v')-F(u,v)\bigr)\ge0 .
\end{gathered}
\end{equation}
Here $u'$ and $v'$ are new leaves below old leaves $u\ne v$, and $\Delta$ vanishes below a common
old leaf. In words, the refined matrix is the old certificate lifted to the new leaves, plus the
nonnegative cost increases $\Delta$ that Du's lifting discards. Write $E'$ for the $3{,}440$ new leaves below exceptional leaves.

\subsection{Supporting planes with a variance term}
The idea is that one law cannot sit close to many different points at once. Give each refined
exceptional history $i\in E'$ its own vector $z_i$, a point at which to take a supporting plane of
the convex function $x\mapsto x^{\mathsf T}Gx$, and let the law choose the average of these planes
with weights proportional to its own exceptional masses. Averaging planes loses the spread of the
points, and the next lemma recovers it.

\begin{lemma}\label{lem:planes}
Let $G\succeq0$, let $y$ be a probability vector on $E'$, and let $z_i$ be any real vectors. For
every $x$,
\[
x^{\mathsf T}Gx\ \ge\ \sum_{i}y_i\bigl(2z_i^{\mathsf T}Gx-\|z_i\|_G^2\bigr)
+\tfrac12\sum_{i,k}y_iy_k\|z_i-z_k\|_G^2,\qquad \|w\|_G^2=w^{\mathsf T}Gw.
\]
\end{lemma}

\begin{proof}
Put $\bar z=\sum_iy_iz_i$. Then $0\le\|x-\bar z\|_G^2=x^{\mathsf T}Gx-2\bar z^{\mathsf T}Gx+\|\bar z\|_G^2$,
and the variance identity $\sum_iy_i\|z_i\|_G^2-\|\bar z\|_G^2=\tfrac12\sum_{i,k}y_iy_k\|z_i-z_k\|_G^2$
rearranges this into the claim.
\end{proof}

The first sum is a supporting plane at each $z_i$, averaged. The second sum, the $G$-variance of
the chosen points, rewards a law for spreading over exceptional histories whose planes differ.

Now fix an interval $0<\Lambda\le r\le U$ and put $y_i=x_i/r$ for $i\in E'$. Since $\widetilde N$
is symmetric and nonnegative, keeping only rows in $E'$ and doubling the entries against regular
columns gives
\[
x^{\mathsf T}\widetilde Nx\ \ge\ r\sum_{i\in E',\,j}y_ix_jD_{ij}\ \ge\ \Lambda\sum_{i\in E',\,j}y_ix_jD_{ij},
\qquad D_{ij}=\begin{cases}\widetilde N_{ij},& j\in E',\\ 2\widetilde N_{ij},& j\notin E'.\end{cases}
\]
In the variance term, $y_k=x_k/r\ge x_k/U$. For a multiplier $t$, adding $t(r-c)\le0$, with $c=U$
when $t\ge0$ and $c=\Lambda$ when $t<0$, keeps the bound valid. Apply Lemma~\ref{lem:planes} to $P^{\mathsf T}GP$ with vectors $w_i$
on the refined leaves, and put $z_i=Pw_i$, a vector on the old leaves; every old vector arises this
way. Then $(P^{\mathsf T}GPw_i)_j=(Gz_i)_{\bar j}$, where $\bar j$ is the old ancestor of $j$, and
$\|w_i\|_{P^{\mathsf T}GP}=\|z_i\|_G$. Writing $r=\sum_jx_j\ones[j\in E']$, we get
$x^{\mathsf T}C'(s)x-s\ge\sum_{i\in E',\,j}y_ix_j\,K_{ij}$ with
\[
H_{ij}=2(Gz_i)_{\bar j}-\|z_i\|_G^2+\Lambda D_{ij}+t\bigl(\ones[j\in E']-c\bigr),
\]
and $K_{ij}=H_{ij}$ for $j\notin E'$, while on $E'\times E'$ the symmetric weights $y_ix_k$ allow
$K$ to be the symmetrised $\tfrac12(H_{ik}+H_{ki})+\|z_i-z_k\|_G^2/(2U)$. The weights $y_ix_j$ sum to
one, so the gain is at least $\min K$. It therefore suffices to verify two finite families of
inequalities, for a target $g$:
\begin{align*}
H_{ij}&\ge g &&(i\in E',\ j\notin E'),\\
\tfrac12(H_{ik}+H_{ki})+\tfrac{1}{2U}\|z_i-z_k\|_G^2&\ge g &&(i,k\in E',\ \text{including } i=k).
\end{align*}

\subsection{The certificate}
The vectors $z_i$ have integer coordinates with denominator $10^8$, two arrays of
$3{,}440\times6{,}298$ entries (one per interval). They were found numerically by optimising the
smallest entries of each row and redistributing slack between transposed entries; the proof uses
only the rational arrays. Exact verification gives:

\begin{center}
\begin{tabular}{cccc}
\toprule
interval for $r$ & $t$ & gain at least & plan\\
\midrule
$[0,\,0.018]$ & & $0.0016009$ & stop at $000$, $123$\\
$[0.018,\,0.215]$ & $0.003$ & $0.0015501$ & refined, planes\\
$[0.215,\,1]$ & $0$ & $0.0014824$ & refined, planes\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
Every strategy falls in one of the three rows, and in each the stated plan and tree give
$x^{\mathsf T}C(s)x\ge s+37/25000$. Lemma~\ref{lem:closure}, with $\ell=s+37/25000\ge s$, gives
\[
R_4\ \ge\ \frac{30240239}{9000000}+\frac{37}{25000}=\frac{30253559}{9000000},
\]
and \eqref{eq:M} gives $M_4\ge 42253559/12000000=3.52112991\ldots$.
\end{proof}

All the charges used are Du's: the bound inherits the validity of his Theorem~10.1, whose
certificates we have not rechecked.

\section{Limits of the method on Du's tree}\label{sec:limits}

A lower bound of Du's form is a bound on $\min_x x^{\mathsf T}C_\beta(s)x$. A single law $x$
therefore caps every such certificate at $x^{\mathsf T}C_\beta(s)x$. This turns questions about
the method into the evaluation of one quadratic form.

\begin{proof}[Proof of Theorem~\ref{thm:limits}(1)]
The file \texttt{du\_plan\_witness.csv} gives a law on $147$ leaves of Du's tree, with integer
weights summing to $999{,}999{,}999$. With Du's plan and charges the value
$x^{\mathsf T}C_\beta(r)x=a+br$ is affine in the formal charge, and exact evaluation gives
$0<b<1$. Lemma~\ref{lem:closure} needs $\ell\ge s$ and the certificate needs
$\ell\le a+bs$, so $\ell\le a/(1-b)$. Exactly,
\[
1+\tfrac34\cdot\frac{a}{1-b}
=\frac{420160483673799370034166655340831}{119280965184064483553209724880000}
<3.5224437 .\qedhere
\]
\end{proof}

At Du's own formal charge $s$, the same law gives $3.5224292$. Our lower bound,
$3.5211299$, uses a different plan for small $r$ and a refined tree, so it is not bound by this
ceiling, but it lies within $0.0014$ of it.

\begin{proof}[Proof of Theorem~\ref{thm:limits}(2)]
Every continuation value satisfies $\rho_k\le 3.41$: label $0$ is known to differ in every
posterior, so the players can keep it, reshuffle labels $1,2,3$ independently, and run the
strategy of Section~\ref{sec:upper}, whose conditional mean is $3.4092\ldots<3.41$. Since
$C_\beta$ is nondecreasing in every charge, replacing all charges by $3.41$ can only raise the
value. Take the law on $51$ leaves in \texttt{obstruction.csv}. For this fixed law, maximise
$x^{\mathsf T}C_\beta x$ over all plans $\beta$. The value is linear in $\beta$, the plans form a
polytope whose vertices are the indicator vectors of antichains of prefixes, and a recursion over
the tree computes the maximum exactly: at each internal prefix, either stop on the whole event
that both histories share it, or continue into its children and add the costs of pairs that
split there. The maximum is
\[
1+\tfrac34\max_\beta x^{\mathsf T}C_\beta x=\frac{14217282816732688403}{4000000160000001600}
<3.5543206 .\qedhere
\]
\end{proof}

The witness in part~(2) is a law on histories evaluated with an optimistic coordinator; it is not a
strategy with that meeting time.

\subsection*{Numerical experiments}
The following are floating-point computations, reported as evidence and not as theorems. For a
fixed plan, local search on the simplex gives upper estimates of $\min_xx^{\mathsf T}C_\beta x$.
Alternating this search with a linear program over plans (a cutting-plane method) estimates the
best plan. Table~\ref{tab:exp} gives the results on Du's tree in days. The left column is a
valid upper bound on what any plan can certify against the laws found; the right column is the
best plan found. Each ceiling is a valid upper bound; differences between rows also reflect which
laws the search found, which is why the last two charge rows are not ordered.

\begin{table}[h]
\centering
\begin{tabular}{lcc}
\toprule
charges $(q_1;\ q_2,q_3,q_4)$ & ceiling over plans & best plan found\\
\midrule
Du: $(3.360;\ 3.25,\,3.22,\,3.251)$ & $\le 3.5334$ & $3.5270$\\
$q_1$ raised to $3.375$ & $\le 3.5345$ & $3.5264$\\
$q_2,q_3,q_4$ raised to $3.33$ & $\le 3.5410$ & $3.5364$\\
$q_2,q_3,q_4$ raised to $3.41$ & $\le 3.5519$ & $3.5420$\\
all charges $3.41$ & $\le 3.5497$ & $3.5440$\\
\midrule
Du's charges, refined tree ($9{,}689$ leaves) & $\le 3.5315$ & $3.5293$\\
\bottomrule
\end{tabular}
\caption{Numerical estimates of the best lower bound obtainable on Du's tree, in days.}
\label{tab:exp}
\end{table}

Two things stand out. First, re-optimising the plan is worth at most about $0.01$, and refining
the tree where the worst laws sit adds about $0.002$. Second, raising the posterior charges
$q_2,q_3,q_4$ by $0.1$ to $0.2$ moves the attainable bound by $0.01$ to $0.02$, while the return
charge $q_1$ hardly matters. The continuation certificates for states two to four are much smaller
problems than the global one ($14$, $11$ and $9$ surviving permutations), so they are the natural
place to look for the next improvement.

\section{Verification and data}\label{sec:data}
All acceptance tests use integers or exact fractions, and every result has two checks written
independently, sharing no code. The first set of scripts was written with the certificates:
\begin{itemize}
\item \texttt{upper/verify.py}: both strategies, the counts $S_t$, the recurrences, the restricted
optimality of Table~\ref{tab:six}, and the comparison with Du's upper bound. No external data.
\item \texttt{lower/verify.py} with \texttt{lower/verify.cpp}: reconstructs Du's cost matrix from his
tree and plan, the decomposition \eqref{eq:decomp}, the small-mass bound and
Theorem~\ref{thm:limits}(2).
\item \texttt{coupling/global\_check.py} with \texttt{coupling/joint.cpp}: the refined matrix
\eqref{eq:refine} and the two families of plane inequalities, using \texttt{planes.npz}.
\item \texttt{du\_plan\_ceiling.py}: Theorem~\ref{thm:limits}(1).
\end{itemize}
Here the Gram products are formed exactly in 64-bit integers after bounding row norms, and the plane
inequalities in 128-bit integers after bounding coordinate sums and matrix entries. The second set
rebuilds everything from the definitions in Section~\ref{sec:lower} and \cite[(40)--(45)]{Du2026}:
\begin{itemize}
\item \texttt{recheck.py}: both upper bounds and Theorem~\ref{thm:limits}(1).
\item \texttt{lower\_recheck.py}: all $3.97\cdot10^7$ entries of Du's matrix, the decomposition
\eqref{eq:decomp}, the small-mass bound, the refined matrix (checking $\widetilde N\ge0$ directly
from $C'$), and both families of plane inequalities with the exact variance term. It finds the exact
minima, which agree with the first set to the twelve digits it prints. Integer products run through
floating-point matrix multiplication on $24$-bit digits, with every partial sum asserted to be an
integer below $2^{53}$ and hence exact.
\item \texttt{limits\_recheck.py}: Theorem~\ref{thm:limits}(2).
\end{itemize}
Eight planted errors in \texttt{lower\_recheck.py} (a larger gain, a wrong charge, a coordinator
that ignores prescribed visits, a gap in the case split, a non-positive-semidefinite $G$, and
others) are each rejected. The scripts that need Du's data read two files from his archive
\cite{DuArchive}, check its SHA-256 digest, and execute no code from it. The complete run takes a
few minutes on a laptop. In the archived copy the C++ sources and the integer arrays
(\texttt{planes.npz}, \texttt{tangents.npz}) are stored as text; \texttt{anc/restore.py} rebuilds
them and checks each against the SHA-256 digest of the original.

\subsection*{Acknowledgement}
Prepared with AI assistance.


\begin{thebibliography}{99}

\bibitem{Alpern1995}
S.~Alpern, The rendezvous search problem, \emph{SIAM J. Control Optim.} \textbf{33} (1995), no.~3,
673--683. \href{https://doi.org/10.1137/S0363012993249195}{doi:10.1137/S0363012993249195}.

\bibitem{Alpern2013}
S.~Alpern, Ten open problems in rendezvous search, in \emph{Search Theory: A Game Theoretic
Perspective} (S.~Alpern, R.~Fokkink, L.~G\k{a}sieniec, R.~Lindelauf, V.\,S.~Subrahmanian, eds.),
Springer, New York, 2013, 223--230.
\href{https://doi.org/10.1007/978-1-4614-6825-7_14}{doi:10.1007/978-1-4614-6825-7\_14}.

\bibitem{AlpernGal2003}
S.~Alpern and S.~Gal, \emph{The Theory of Search Games and Rendezvous}, Kluwer, Boston, 2003.
\href{https://doi.org/10.1007/b100809}{doi:10.1007/b100809}.

\bibitem{AndersonWeber1990}
E.\,J.~Anderson and R.\,R.~Weber, The rendezvous problem on discrete locations, \emph{J. Appl.
Probab.} \textbf{27} (1990), no.~4, 839--851.
\href{https://doi.org/10.2307/3214827}{doi:10.2307/3214827}.

\bibitem{CFK2026a}
J.~Cembrano, F.~Fischer and M.~Klimm, Faster symmetric rendezvous I: finitely many locations,
arXiv:2604.02058v4, 2026.

\bibitem{CFK2026b}
J.~Cembrano, F.~Fischer and M.~Klimm, Faster symmetric rendezvous II: asymptotics,
arXiv:2612.13935v1, 2026.

\bibitem{Du2026}
D.~Du, Anderson--Weber is not asymptotically optimal for symmetric rendezvous on complete graphs,
arXiv:2612.11388v1, 2026.

\bibitem{DuArchive}
D.~Du, Mozart Cafe verification archive, version 1.0.0, GitHub release, 2026.
\url{https://github.com/Duke1968/mozart-cafe-verification/releases/tag/v1.0.0}, accessed
17 December 2026.

\bibitem{Long2026}
C.\,D.~Long, Mozart Caf\'e rendezvous, GitHub repository long-mathematics/mozart-cafe-rendezvous,
commit of 10 December 2026, \url{https://github.com/long-mathematics/mozart-cafe-rendezvous},
accessed 17 December 2026.

\bibitem{LongHexagon}
C.\,D.~Long, Beyond the Mozart Caf\'e: the asymptotic value of symmetric rendezvous on complete
graphs, Hexagon preprint 2612.01001, 2026.

\bibitem{Weber2009}
R.~Weber, The Anderson--Weber strategy is not optimal for symmetric rendezvous search on $K_4$,
arXiv:0912.0670, 2009.

\bibitem{Weber2012}
R.~Weber, Optimal symmetric rendezvous search on three locations, \emph{Math. Oper. Res.}
\textbf{37} (2012), no.~1, 111--122.
\href{https://doi.org/10.1287/moor.1110.0528}{doi:10.1287/moor.1110.0528}.

\end{thebibliography}
\end{document}